\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}

\hypersetup{
  pdftitle={Euler's 1747 conjecture on sums of integers with restricted prime factors},
  pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer},
  pdfsubject={An explicit proof of Euler's restricted additive conjecture},
  pdfkeywords={Euler, additive number theory, four squares, Hurwitz quaternions, Hecke operators}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Af}{\mathbb A_f}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Pthree}{\mathcal P_3}
\newcommand{\HH}{\mathcal H}
\newcommand{\nrd}{\operatorname{nrd}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\PB}{\operatorname{PB}^{\times}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\mixed}{\mathrm{mix}}
\allowdisplaybreaks[1]

\title[Euler's 1747 conjecture]{Euler's 1747 conjecture on sums of integers\protect\\ with restricted prime factors}
\author[W. Howe]{Will Howe}
\email{howew@purdue.edu}
\author[G. Huffman]{Grant Huffman}
\email{huffma97@purdue.edu}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\email{jenwin@purdue.edu}
\author[L. Kruer]{Liam Kruer}
\email{kruerl@purdue.edu}
\date{November 12, 2026}

\begin{document}
\begin{abstract}
We prove that every positive integer congruent to $2$ modulo $4$ is a sum
of two positive integers whose prime factors are all congruent to $1$ modulo
$4$, with $1$ admitted as a summand. Euler proposed this statement in a
letter to Goldbach dated May 6, 1747. The proof counts representations by
four squares and bounds those containing a common prime divisor congruent
to $3$ modulo $4$ in either coordinate pair. An average over a nonsplit
torus normalizer converts the quaternionic Hecke bound into an error
independent of the sieving prime. Elementary estimates then give the
explicit threshold $64^4$. An exact finite arithmetic certificate covers
the remaining $4{,}194{,}304$ integers in the required residue class.
\end{abstract}
\maketitle

\section{Introduction}

Let
\[
 \Pthree=\{p\text{ prime}:p\equiv3\pmod4\},\qquad
 \mathcal A=\{a\in\Z_{>0}:p\mid a\Longrightarrow p\equiv1\pmod4\}.
\]
The integer $1$ belongs to $\mathcal A$. In his letter to Goldbach of May 6,
1747, Euler proposed that every integer of the form $4m+2$ can be split
into two integers of the form $4x+1$, each having no divisor of the form
$4p-1$. This is the assertion proved here. The statement appears in
Letter 115 of the collected correspondence, together with a discussion
in editorial note 10 \cite[pp.~935--936]{Euler}.

Dietmann and Elsholtz proved that every sufficiently large positive
integer congruent to $2$ modulo $4$ has the required decomposition
\cite{DE}. Their argument uses a result of Greaves on four squares with
two prime variables. We obtain an explicit threshold by counting all
four-square representations and estimating the unwanted common divisors
of the two coordinate pairs.

\begin{theorem}\label{thm:main}
Every positive integer $n\equiv2\pmod4$ admits a decomposition
\[
 n=a+b,\qquad a,b\in\mathcal A.
\]
\end{theorem}

The quantitative part of the proof establishes the result for
$n\ge64^4=16{,}777{,}216$ after removing factors from $\mathcal A$.
Section~\ref{sec:finite} gives an exact arithmetic certificate for the
finite range below this threshold. The spectral ingredient is the
weight-two Ramanujan--Petersson bound, applied through the
Jacquet--Langlands correspondence. All auxiliary constants are explicit.

\section{Four-square representations and prime obstructions}

Write $\sigma(u)=\sum_{d\mid u}d$ and $\tau(u)=\sum_{d\mid u}1$.
We first remove a multiplicative factor that already belongs to
$\mathcal A$.

\begin{lemma}\label{lem:reduction}
To prove Theorem~\ref{thm:main}, it suffices to consider $n=2m$, where $m$
is odd and every prime divisor of $m$ belongs to $\Pthree$.
\end{lemma}
\begin{proof}
For any odd $m$, write $m=gm_0$, where $g\in\mathcal A$ and every prime
divisor of $m_0$ belongs to $\Pthree$. If $2m_0=a+b$ with
$a,b\in\mathcal A$, then $2m=ga+gb$ has the same property.
\end{proof}

For the remainder of the analytic argument, $n=2m$ satisfies
Lemma~\ref{lem:reduction}. Put
\[
 \mathcal R(n)=\{(x_1,x_2,x_3,x_4)\in\Z^4:
                    x_1^2+x_2^2+x_3^2+x_4^2=n\}.
\]
These are signed, ordered representations. Jacobi's four-square formula
gives
\begin{equation}\label{eq:four-squares}
 R(n):=|\mathcal R(n)|=24\sigma(m).
\end{equation}
Exactly two coordinates are odd, since a square is $0$ or $1$ modulo $4$.
Let $\mathcal R_{\mixed}(n)$ consist of the representations in which each
of $(x_1,x_2)$ and $(x_3,x_4)$ has opposite parity. Permuting coordinates
shows that the six possible placements of the odd coordinates occur
equally often. Four of them have the required parity, so
\begin{equation}\label{eq:mixed-count}
 |\mathcal R_{\mixed}(n)|=16\sigma(m)=\frac23R(n).
\end{equation}

For $p\in\Pthree$, let $b_p(n)$ count the elements of
$\mathcal R_{\mixed}(n)$ for which
\[
 (p\mid x_1\text{ and }p\mid x_2)
 \quad\text{or}\quad
 (p\mid x_3\text{ and }p\mid x_4).
\]
Since $-1$ is a quadratic nonresidue modulo $p$, the implication
$p\mid x^2+y^2\Longrightarrow p\mid x,y$ holds. Consequently, any
representation outside all these exceptional sets supplies two positive
odd summands in $\mathcal A$. It is therefore enough to prove
\begin{equation}\label{eq:goal}
 \sum_{p\in\Pthree}b_p(n)<\frac23R(n).
\end{equation}

\section{A uniform quaternionic estimate}\label{sec:hecke}

\begin{proposition}\label{prop:small-prime}
For every $p\in\Pthree$,
\begin{equation}\label{eq:small-prime}
 \frac{b_p(n)}{R(n)}
 \le \frac{2}{p(p-1)}
       +\ind_{p>3}\frac{\tau(m)\sqrt m}{3\sigma(m)}.
\end{equation}
\end{proposition}

The estimate follows from a Hecke action on a finite quotient associated
with the Hurwitz order.

\subsection{The Hurwitz order and its finite quotient}
Let $B=\Q+\Q i+\Q j+\Q k$ be the Hamilton quaternion algebra, where
$i^2=j^2=-1$ and $k=ij=-ji$. Its reduced norm is
\[
 \nrd(a+bi+cj+dk)=a^2+b^2+c^2+d^2.
\]
The Hurwitz order is
\[
 \HH=\Z^4\ \cup\ (\Z+\tfrac12)^4,
\]
with coordinates interpreted in the basis $1,i,j,k$. Its 24 units are
the eight coordinate units and the sixteen elements
$(\pm1\pm i\pm j\pm k)/2$.

The order $\HH$ is norm-Euclidean. Indeed, rounding four real coordinates
to integers gives a remainder of norm at most $1$. Equality requires
all four coordinates to be half-integers, in which case a Hurwitz
half-integer gives remainder zero. Euclidean division implies that every
right ideal is principal. In particular, the right ideal class number
of $\HH$ is one.

Let $Q_m=\{\alpha\in\HH:\nrd(\alpha)=m\}$. Right multiplication by
$1+i$ is a bijection
\begin{equation}\label{eq:hurwitz-bijection}
 Q_m\longrightarrow\mathcal R(2m).
\end{equation}
For the inverse, divide an integral quaternion of norm $2m$ by $1+i$.
The new coordinates are halves of the sums and differences in two
coordinate pairs. The two odd coordinates of the original quaternion
ensure that all four new coordinates are integers or all four are
strict half-integers. Thus the inverse belongs to $\HH$.

Fix $p\in\Pthree$ with $p\nmid m$. The algebra $B$ splits at every odd
prime, and reduction identifies $\HH/p\HH$ with $M_2(\F_p)$, with
reduced norm corresponding to determinant. Write
\[
 G_p=\PGL_2(\F_p),\qquad
 \rho_p:\{\alpha\in\HH:p\nmid\nrd(\alpha)\}\longrightarrow G_p.
\]
Let $\Gamma_p=\rho_p(\HH^\times)$ and $Y_p=\Gamma_p\backslash G_p$.
The only units with scalar reduction are $\pm1$, so
\begin{equation}\label{eq:group-sizes}
 |\Gamma_p|=12,\qquad |Y_p|=\frac{p(p^2-1)}{12}.
\end{equation}
We equip $\C[Y_p]$ with the counting inner product.

\subsection{The Hecke operator and its spectral bound}
For $m$ odd and $p\nmid m$, define
\begin{equation}\label{eq:hecke-def}
 (T_m f)(\Gamma_p g)
   =\frac1{24}\sum_{\alpha\in Q_m}
                     f(\Gamma_p\rho_p(\alpha)g).
\end{equation}
Right multiplication by a unit permutes the left-unit classes in $Q_m$,
so this is well-defined. It commutes with right translation by $G_p$.
Quaternion conjugation permutes $Q_m$ and gives projective inversion,
which proves self-adjointness. Equations~\eqref{eq:four-squares} and
\eqref{eq:hurwitz-bijection} give $T_m\ind=\sigma(m)\ind$.

The function
\[
 \chi_p(\Gamma_p g)=\left(\frac{\det(g)}p\right)
\]
is well-defined because a scalar changes the determinant by a square
and every element of $\Gamma_p$ has square determinant. It satisfies
$T_m\chi_p=(\frac mp)\sigma(m)\chi_p$.

\begin{lemma}\label{lem:spectrum}
On $\{\ind,\chi_p\}^{\perp}$, the operator norm of $T_m$ is at most
$\tau(m)\sqrt m$.
\end{lemma}
\begin{proof}
Let $\PB$ denote the algebraic group of projective units of $B$.
At a finite prime $\ell\ne p$, take
the projective image of $\HH_\ell^\times$ as the local level. At $p$,
take the kernel of reduction from $\PGL_2(\Z_p)$ to $G_p$. Denote the
product of these compact open subgroups by $U(p)$. The class-number-one
property gives
\begin{equation}\label{eq:adelic-quotient}
 \PB(\Q)\backslash\PB(\Af)/U(p)\simeq Y_p.
\end{equation}
To see the stabilizer, choose an integral representative at every finite
place. A rational quaternion carrying one such representative to another
can, after rational rescaling, be taken to be a Hurwitz unit. Its remaining
action at $p$ is precisely $\Gamma_p$.

The usual unramified Hecke correspondence of index $m$ on
\eqref{eq:adelic-quotient} is \eqref{eq:hecke-def}. In fact, its local
right cosets at $\ell^e\parallel m$ specify integral right ideals of
reduced norm $\ell^e$. Combining these local ideals gives the integral
right ideals of reduced norm $m$. Each is $\alpha\HH$ for an
$\alpha\in Q_m$, unique up to right multiplication by a unit.
Returning to integral representatives gives $\rho_p(\alpha^{-1})$ at
$p$. Conjugation sends these right-unit classes to the left-unit classes
in \eqref{eq:hecke-def}, since projectively
$\alpha^{-1}=\overline\alpha$.

One-dimensional automorphic representations factor through the reduced
norm. Their restrictions to $Y_p$ depend only on the determinant in
$\F_p^\times/(\F_p^\times)^2$, so lie in the span of $\ind$ and $\chi_p$.
The Jacquet--Langlands correspondence transfers the remaining
representations to weight-two cuspidal representations, unramified at
every prime dividing $m$ \cite[\S16]{JL}. This use of the correspondence
and the weight-two spectral bound is also described in
\cite[\S8.4]{EMV}.

By Ramanujan--Petersson, at an unramified prime $\ell$ the normalized
Satake parameters $u_\ell,v_\ell$ have absolute value $1$
\cite{Deligne}. In the normalization of \eqref{eq:hecke-def}, the
index-$\ell^e$ eigenvalue is
\[
 \ell^{e/2}\sum_{r=0}^{e}u_\ell^r v_\ell^{e-r}.
\]
The triangular cosets with diagonal
$(\ell^r,\ell^{e-r})$ have multiplicity $\ell^r$ and spherical factor
$\ell^{(e-2r)/2}$. Their product is $\ell^{e/2}$, giving the displayed
normalization. The eigenvalue is at most $(e+1)\ell^{e/2}$ in absolute
value. Multiplication over $\ell^e\parallel m$ proves the lemma.
\end{proof}

\subsection{Averaging over a torus normalizer}
Since $p\equiv3\pmod4$, the subalgebra $\F_p[i]$ is the field
$\F_{p^2}$. Let
\[
 C_p=\F_p[i]^\times/\F_p^\times\subset G_p,\qquad
 K_p=C_p\cup C_p\rho_p(j).
\]
Conjugation by $j$ induces the nontrivial field automorphism, so $K_p$ is
a subgroup of order $2(p+1)$. An invertible quaternion has its first or
its second coordinate pair zero modulo $p$ exactly when its projective
reduction belongs to $K_p$. Since $\rho_p(1+i)\in C_p$, multiplication
by $1+i$ preserves this condition.

The intersection $\Gamma_p\cap K_p$ consists of the four projective
classes of $1,i,j,k$. Let
\[
 \mathcal O_p=\{\Gamma_p k:k\in K_p\},\quad f_p=\ind_{\mathcal O_p},
 \quad \mu_p=\frac{|\mathcal O_p|}{|Y_p|}=\frac6{p(p-1)}.
\]
There are $(p+1)/2$ points in $\mathcal O_p$. Each left-unit class whose
reduction lies in $\mathcal O_p$ has exactly eight elements reducing
into $K_p$. Counting all representations therefore gives
\begin{equation}\label{eq:bad-operator}
 b_p(n)\le 8(T_m f_p)(\Gamma_p).
\end{equation}

The function $f_p$ is invariant under right translation by $K_p$.
The same is true of $T_mf_p$, hence
\begin{equation}\label{eq:orbit-average}
 (T_mf_p)(\Gamma_p)
     =\frac{\ip{f_p}{T_mf_p}}{|\mathcal O_p|}.
\end{equation}
The norm map $\F_{p^2}^\times\to\F_p^\times$ is surjective. The orbit
$\mathcal O_p$ therefore has equally many points in the two determinant
classes. Thus $f_p-\mu_p\ind$ is orthogonal to both $\ind$ and
$\chi_p$, and
\[
 \norm{f_p-\mu_p\ind}_2^2=|\mathcal O_p|(1-\mu_p).
\]
Lemma~\ref{lem:spectrum} and \eqref{eq:orbit-average} imply
\begin{equation}\label{eq:torus-bound}
 (T_mf_p)(\Gamma_p)
 \le \sigma(m)\mu_p+\tau(m)\sqrt m(1-\mu_p).
\end{equation}
For $p=3$ one has $\mu_p=1$, so the second term vanishes.
Combining \eqref{eq:bad-operator} and \eqref{eq:torus-bound} with
$R(n)=24\sigma(m)$ proves Proposition~\ref{prop:small-prime} when
$p\nmid m$.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:small-prime}]
Suppose $p\mid m$. If a coordinate pair is divisible by $p$, the other
pair has sum of squares zero modulo $p$, so all four coordinates are
divisible by $p$. Hence $b_p(n)=0$ when $p^2\nmid m$ and
$b_p(n)=16\sigma(m/p^2)$ otherwise. Writing $m=p^e u$ gives
\[
 \frac{\sigma(m/p^2)}{\sigma(m)}
   =\frac{p^{e-1}-1}{p^{e+1}-1}<\frac1{p^2}.
\]
It follows that $b_p(n)/R(n)\le2/(3p^2)\le2/[p(p-1)]$.
\end{proof}

\section{Large primes and elementary lattice counting}

For $t\ge0$, let $N_{\mixed}(t)$ be the number of signed, ordered pairs
$(x,y)\in\Z^2$ with opposite parity and $x^2+y^2\le t$.

\begin{lemma}\label{lem:lattice}
For every $t\ge0$, one has $N_{\mixed}(t)\le2(t+1)$.
\end{lemma}
\begin{proof}
Each orbit under quarter-turns has four elements and a unique
representative with $x>0$ and $y\ge0$. Write
\[
 x+y=2u+1,\qquad x-y=2v+1,
 \qquad u\ge0,\quad -u\le v\le u.
\]
Assign to this pair the positive integer $L=u^2+u+v+1$.
For fixed $u$, these labels run from $u^2+1$ to $(u+1)^2$.
The labels are therefore distinct. Moreover,
\[
 \frac{x^2+y^2+1}{2}=L+v^2\ge L.
\]
At most $\lfloor(t+1)/2\rfloor$ labels can occur. Multiplication by
four gives the claimed upper bound.
\end{proof}

Define
\[
 M(n)=\max_{1\le u\le n}
       \prod_{\substack{q^e\parallel u\\q\equiv1\ (4)}}(e+1).
\]
The two-square formula implies $r_2(u)\le4M(n)$ for $1\le u\le n$,
where $r_2$ counts signed, ordered representations.

\begin{lemma}\label{lem:large-prime}
For every $P\ge3$,
\begin{equation}\label{eq:large-prime}
 \frac1{R(n)}\sum_{\substack{p>P\\p\in\Pthree}}b_p(n)
 \le\frac43M(n)
 \left(
   \sum_{\substack{p>P\\p\in\Pthree}}\frac1{p^2}
   +\frac{\#\{p\in\Pthree:P<p\le\sqrt n\}}{n}
 \right).
\end{equation}
\end{lemma}
\begin{proof}
If $p$ divides the first coordinate pair, divide that pair by $p$.
Lemma~\ref{lem:lattice} leaves at most $2(n/p^2+1)$ possibilities.
The other pair has positive norm, because its coordinates have
opposite parity, and has at most $4M(n)$ representations. Accounting
for either pair gives
\[
 b_p(n)\le16M(n)(n/p^2+1).
\]
Such a prime is at most $\sqrt n$, since the pair it divides is nonzero.
Sum this estimate and use $R(n)=24\sigma(m)\ge12n$.
\end{proof}

\section{Explicit arithmetic estimates}\label{sec:constants}

\begin{lemma}\label{lem:divisors}
Under the hypotheses of Lemma~\ref{lem:reduction},
\begin{equation}\label{eq:divisor-estimates}
 \frac{\tau(m)m}{\sigma(m)}\le\frac{23}{10}m^{1/5},
 \qquad M(n)\le\frac{11}{5}n^{1/5}.
\end{equation}
\end{lemma}
\begin{proof}
For $p^e\parallel m$, $e\ge1$, one has
\[
 \frac{(e+1)p^e}{\sigma(p^e)p^{e/5}}
   \le\frac{p}{p+1}\frac{e+1}{p^{e/5}}.
\]
For the second bound, the corresponding local factor is
$(e+1)/q^{e/5}$. At a prime at least $32$, both factors are at most
$1$, since $e+1\le2^e\le p^{e/5}$.

For smaller primes, the ratio of successive values of
$(e+1)/p^{e/5}$ is $(e+2)/((e+1)p^{1/5})$, which decreases with $e$.
The maximizing positive exponent is therefore determined by
$(e+2)^5\le p(e+1)^5$. The required values are
\begin{center}
\begin{tabular}{c@{\quad}rrrrrr}
\toprule
$p\in\Pthree$, $p<32$ & $3$ & $7$ & $11$ & $19$ & $23$ & $31$\\
Maximizing positive $e$ & $4$ & $2$ & $1$ & $1$ & $1$ & $1$\\
\midrule
$q\equiv1\pmod4$, $q<32$ & $5$ & $13$ & $17$ & $29$ &&\\
Maximizing positive $e$ & $2$ & $1$ & $1$ & $1$ &&\\
\bottomrule
\end{tabular}
\end{center}
Taking the maximum with $1$ allows each prime to be absent. The
products of the fifth powers of the resulting local bounds are
\begin{align*}
 C_1^5&=\frac{183143120027364343}{2849934139195392}
          <\left(\frac{23}{10}\right)^5,\\
 C_2^5&=\frac{7962624}{160225}
          <\left(\frac{11}{5}\right)^5.
\end{align*}
Multiplication over the prime factors proves both assertions.
\end{proof}

\begin{lemma}\label{lem:prime-sums}
The following bounds hold for real $t\ge0$ and $P\ge3$.
\begin{align}
 \#\{p\in\Pthree:3<p\le t\}&\le\frac{2t}{15}+1,
                                                      \label{eq:prime-count}\\
 \sum_{\substack{p>P\\p\in\Pthree}}\frac1{p^2}
       &\le\frac2{15P}+\frac2{P^2},                    \label{eq:prime-tail}\\
 2\sum_{p\in\Pthree}\frac1{p(p-1)}&<\frac{21}{50}.
                                                      \label{eq:prime-density}
\end{align}
\end{lemma}
\begin{proof}
Every prime in $\Pthree$ exceeding $3$ belongs to one of the eight
residue classes
\[
 \mathcal S=\{7,11,19,23,31,43,47,59\}\pmod{60}.
\]
Let $A(t)$ count the positive integers at most $t$ in these classes.
Checking the eight jumps in one period gives
\[
 -\frac{14}{15}\le A(t)-\frac{2t}{15}\le\frac{14}{15}.
\]
Periodicity extends the bound to every $t\ge0$, and proves
\eqref{eq:prime-count}. For $t\ge P$ it also gives
\[
 A(t)-A(P)\le\frac2{15}(t-P)+2.
\]
Partial summation yields
\[
 \sum_{\substack{k>P\\k\bmod60\in\mathcal S}}\frac1{k^2}
 =2\int_P^\infty\frac{A(t)-A(P)}{t^3}\,dt
 \le\frac2{15P}+\frac2{P^2}.
\]
For $P\ge3$, this set contains all the primes in
\eqref{eq:prime-tail}. Finally, direct summation through $60$ gives
\begin{multline*}
 2\sum_{p\in\Pthree}\frac1{p(p-1)}\\
 \le\sum_{p\in\{3,7,11,19,23,31,43,47,59\}}\frac2{p(p-1)}
   +\frac{120}{59}\left(\frac2{15\cdot60}+\frac2{60^2}\right)
 <\frac{21}{50}.
\end{multline*}
Here $p/(p-1)\le60/59$ for $p>60$, so
\eqref{eq:prime-tail} bounds the remainder.
\end{proof}

\section{The analytic range}

\begin{proposition}\label{prop:analytic}
Suppose $n=2m\ge64^4$, where $m$ is odd and all its prime divisors
belong to $\Pthree$. Then $n\in\mathcal A+\mathcal A$.
\end{proposition}
\begin{proof}
Set $X=n^{1/4}\ge64$ and $P=2X$. Proposition~\ref{prop:small-prime},
Lemma~\ref{lem:divisors}, and \eqref{eq:prime-count} give
\begin{align}
 \frac1{R(n)}\sum_{\substack{p\le P\\p\in\Pthree}}b_p(n)
 &\le\frac{21}{50}
   +\frac{\tau(m)\sqrt m}{3\sigma(m)}\left(\frac{4X}{15}+1\right)
                                                        \notag\\
 &\le\frac{21}{50}
   +\frac{23}{30}\,2^{3/10}X^{-1/5}
                         \left(\frac4{15}+\frac1X\right).
                                                        \label{eq:small-total}
\end{align}
For the large primes, Lemmas~\ref{lem:large-prime}--\ref{lem:prime-sums}
give
\begin{align}
 \frac1{R(n)}\sum_{\substack{p>P\\p\in\Pthree}}b_p(n)
 &\le\frac{44}{15}X^{4/5}
   \left(\frac1{15X}+\frac1{2X^2}
                      +\frac2{15X^2}+\frac1{X^4}\right)
                                                        \notag\\
 &=\frac{44}{15}X^{-1/5}
                  \left(\frac1{15}+\frac{19}{30X}+\frac1{X^3}\right).
                                                        \label{eq:large-total}
\end{align}
The prime-count term in \eqref{eq:large-prime} was bounded by
$2/(15\sqrt n)+1/n$.

For $X\ge64$,
\[
 X^{-1/5}\le\frac49,\qquad 2^{3/10}<\frac54,\qquad X^{-1}\le\frac1{64}.
\]
The first two inequalities follow by raising to the fifth and tenth
powers. Adding \eqref{eq:small-total} and \eqref{eq:large-total} now gives
\begin{align*}
 \frac1{R(n)}\sum_{p\in\Pthree}b_p(n)
 &\le\frac{21}{50}
   +\frac{23}{30}\cdot\frac54\cdot\frac49
                          \left(\frac4{15}+\frac1{64}\right)\\
 &\hspace{1.7em}
   +\frac{44}{15}\cdot\frac49
                          \left(\frac1{15}+\frac{19}{30\cdot64}
                                              +\frac1{64^3}\right)\\
 &=\frac{21235493}{33177600}<\frac23.
\end{align*}
Equations~\eqref{eq:mixed-count} and \eqref{eq:goal} therefore supply
the required representation.
\end{proof}

\section{The finite range}\label{sec:finite}

We give the finite arithmetic certificate in terms of binary indicators
and finite sets. Put $H=2^{22}-1=4{,}194{,}303$ and define
\begin{equation}\label{eq:epsilon}
 \varepsilon_j=
 \prod_{\substack{p\le4096\\p\in\Pthree}}
 \left(1-\left\lfloor\frac{4j+1}{p}\right\rfloor
          +\left\lfloor\frac{4j}{p}\right\rfloor\right)
 \quad(0\le j\le H),
 \qquad \varepsilon_j=0\quad(j<0).
\end{equation}
Each factor is $0$ if $p\mid4j+1$ and is $1$ otherwise. Thus
$\varepsilon_j\in\{0,1\}$.

\begin{lemma}\label{lem:indicator}
For $0\le j\le H$, one has $\varepsilon_j=1$ exactly when
$4j+1\in\mathcal A$.
\end{lemma}
\begin{proof}
The integer $4j+1\le64^4-3$ is odd and congruent to $1$ modulo $4$.
Its prime factors belonging to $\Pthree$ occur an even number of times,
counting multiplicity. If any occur, at least two occur. At least one
of these factors is then no larger than $\sqrt{4j+1}<4096$.
Formula~\eqref{eq:epsilon} detects precisely this possibility.
\end{proof}

Let $J=\{0\le i\le78:\varepsilon_i=1\}$. The corresponding possible
summands are
\begin{align*}
 \{4i+1:i\in J\}=\{&1,5,13,17,25,29,37,41,53,61,65,73,85,89,97,\\
 &101,109,113,125,137,145,149,157,169,173,181,185,\\
 &193,197,205,221,229,233,241,257,265,269,277,281,\\
 &289,293,305,313\}.
\end{align*}
For $1\le a\le313$, $a\equiv1\pmod4$, define the exact integer
\begin{equation}\label{eq:uncovered}
 U(a)=\sum_{k=0}^{H}
        \prod_{i=0}^{(a-1)/4}
                      (1-\varepsilon_i\varepsilon_{k-i}).
\end{equation}
It counts the indices still unrepresented when the first summand is
at most $a$. Table~\ref{tab:finite} records successive values of
\eqref{eq:uncovered}; all quantities are integers.

\begin{table}[htbp]
\centering
\caption{The finite arithmetic certificate. Each column pair gives an
upper bound $a$ for the first summand and the number $U(a)$ of indices
remaining.}\label{tab:finite}
\begin{tabular}{r r@{\qquad}r r@{\qquad}r r}
\toprule
$a$ & $U(a)$ & $a$ & $U(a)$ & $a$ & $U(a)$\\
\midrule
1   & 2\,849\,643 & 101 & 6\,561 & 229 & 8\\
13  & 1\,261\,334 & 149 & 756    & 277 & 2\\
29  &   364\,708 & 193 & 57     & 289 & 1\\
61  &    71\,867 & 205 & 23     & 313 & 0\\
\bottomrule
\end{tabular}
\end{table}

The evaluation in the table can equivalently be performed by the
following finite-set recurrence, which specifies every removal. Start
with $C_0=\{0,1,\ldots,H\}$. In increasing order, for each $i\in J$
replace the current set $C$ by
\begin{equation}\label{eq:finite-recurrence}
 C\setminus\{k:i\le k\le H,\ \varepsilon_{k-i}=1\}.
\end{equation}
The indicators themselves are obtained by starting with all indices
retained and, for each of the $287$ primes $p\le4096$ in $\Pthree$,
removing the progression
\[
 \frac{3p-1}{4},\quad\frac{3p-1}{4}+p,\quad
 \frac{3p-1}{4}+2p,\quad\ldots\quad\text{through }H.
\]
There are $1{,}344{,}661$ retained indices. The recurrence
\eqref{eq:finite-recurrence} ends with the empty set, as recorded by
$U(313)=0$.

\begin{proposition}\label{prop:finite}
For every $n\equiv2\pmod4$ with $2\le n<64^4$, there are
$a,b\in\mathcal A$ such that $n=a+b$. The smaller summand can be
chosen at most $313$.
\end{proposition}
\begin{proof}
Write $n=4k+2$, where $0\le k\le H$. Since $U(313)=0$, one of the
factors in the $k$th product in \eqref{eq:uncovered} vanishes. Thus
$\varepsilon_i=\varepsilon_{k-i}=1$ for some $0\le i\le78$ with
$i\le k$. Lemma~\ref{lem:indicator} gives
\[
 n=(4i+1)+(4(k-i)+1)\in\mathcal A+\mathcal A.
\]
One of these summands is at most $313$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use Lemma~\ref{lem:reduction} to write $n=g(2m_0)$ with
$g\in\mathcal A$ and every prime divisor of $m_0$ in $\Pthree$.
Proposition~\ref{prop:analytic} applies if $2m_0\ge64^4$.
Proposition~\ref{prop:finite} applies otherwise. In both cases,
multiply the resulting two summands by $g$.
\end{proof}

\section*{Acknowledgment}
OpenAI Codex generated the mathematical argument, performed the exact
calculations, and drafted the manuscript under human direction.

\end{document}